\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Nine double sums for 1/pi: winding numbers, a modular curve and beta integrals},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\subt}[1]{\subsection{#1}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Imn}{\operatorname{Im}}
\newcommand{\Res}{\mathcal B}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\thx}{\theta_x}
\newcommand{\thy}{\theta_y}
\allowdisplaybreaks[1]
\title[Nine double sums for $1/\pi$]{Nine double sums for $1/\pi$: winding numbers, a modular curve and beta integrals}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\begin{document}
\begin{abstract}
Two methods are developed for series for $1/\pi$ whose terms are binomial double sums, and applied to the nine evaluations of Z.-W.~Sun listed as Conjecture~4.1 of van Hoeij, Tsai and Ye. In the first, a differential decomposition on a double cover expresses a series through integer winding numbers of algebraic sections; a B\'ezout bound and a quadratic norm determine the integers. It proves three evaluations without a modular parametrization, among them the seventh, where an outer binomial coefficient absent from the printed conjecture is essential. In the second, four first-order differential certificates for a beta integral reduce two evaluations to classical series of Ramanujan. The other four are treated on a level-$30$ modular curve. Each evaluation has a companion whose weight involves the inner summation index. Jandhyala proved four of the nine series by modular parametrizations and Park deposited Lean formalizations of all nine; no priority is claimed for the evaluations.
\end{abstract}
\maketitle
\tableofcontents

\setcounter{section}{-1}
\section{Introduction and main results}\label{s0}
Ramanujan-type series for $1/\pi$ admit extensions in which the $n$th term is itself a finite binomial sum depending on a second parameter. Two kernels of this kind occur in conjectures of Z.-W.~Sun \cite{Sun23,Sun14}. For $n\ge0$ let
\begin{align*}
 F_n(x)&=\sum_{k=0}^n\binom nk\binom{n+2k}{2k}\binom{2k}{k}x^{n-k}
 =\sum_{k=0}^n\frac{(n+2k)!}{k!^3(n-k)!}\,x^{n-k},\\
 v_n(x)&=\sum_{k=0}^n\frac{\binom{2k}{k}^2\binom{2n-2k}{n-k}^2}{\binom nk}\,x^k .
\end{align*}
The nine evaluations below form Conjecture~4.1 of van Hoeij, Tsai and Ye \cite{vHTY}. They are labelled $U_1,\dots,U_7$ and $V_1,V_2$ in the order of \cite[(4.3)--(4.11)]{vHTY} and are written with the integer weights of \cite{Sun23,Sun14}; in $(U_4)$ we put $A_0=(145+30\sqrt6)^{1/3}$.
\begin{align*}
\sum_{n\ge0}\frac{357n+103}{2160^n}\binom{2n}nF_n(-324)&=\frac{90}{\pi},\tag{$U_1$}\\
\sum_{n\ge0}\frac{n}{3645^n}\binom{2n}nF_n(486)&=\frac{10}{3\pi},\tag{$U_2$}\\
\sum_{n\ge0}\frac{6n+1}{(-1728)^n}\binom{2n}nF_n(-324)&=\frac{24}{25\pi}\sqrt{375+120\sqrt{10}},\tag{$U_3$}\\
\sum_{n\ge0}\frac{4n+1}{(-160)^n}\binom{2n}nF_n(-20)&=\frac{\sqrt{30}\,(5+A_0)}{5\pi\sqrt{A_0}},\tag{$U_4$}\\
\sum_{n\ge0}\frac{1290n+289}{27648^n}\binom{2n}nF_n(-2160)&=\frac{96\sqrt{15}}{\pi},\tag{$U_5$}\\
\sum_{n\ge0}\frac{804n+49}{276480^n}\binom{2n}nF_n(12096)&=\frac{120\sqrt{15}}{\pi},\tag{$U_6$}\\
\sum_{n\ge0}(24n+5)\Big(\frac{2}{135}\Big)^{\!n}\binom{2n}nF_n\Big(\!-\frac{27}{8}\Big)&=\frac{3(5\sqrt6+4\sqrt{15})}{2\pi},\tag{$U_7$}\\
\sum_{n\ge0}\frac{28n+5}{576^n}\binom{2n}nv_n(5)&=\frac{9(2+\sqrt2)}{\pi},\tag{$V_1$}\\
\sum_{n\ge0}\frac{182n+31}{576^n}\binom{2n}nv_n\Big(\!-\frac{25}{16}\Big)&=\frac{189}{2\pi}.\tag{$V_2$}
\end{align*}
The identity printed as \cite[(5.7)]{Sun23} lacks the factor $\binom{2n}{n}$ of $(U_7)$. The statement with the factor is \cite[(4.9)]{vHTY}, and it is the one proved below; \S\ref{s8} shows that the printed version is false and locates the role of the factor. The following table lists, for each case, the conjecture, the earlier proofs known to us and the sections containing the proof given below.
\begin{center}\small
\begin{tabular}{@{}l c c l l l@{}}\toprule
Cases & Kernel & In \cite{vHTY} & Stated in & Earlier proofs & Proof\\\midrule
$U_1,U_2$ & $F_n$ & (4.3), (4.4) & \cite[(5.1), (5.2)]{Sun23} & \cite{Jan}, \cite{Park90}, \cite{ParkF} & \S\S\ref{s9}--\ref{s13}\\
$U_3,U_4$ & $F_n$ & (4.5), (4.6) & \cite[(5.3), (5.4)]{Sun23} & \cite{Jan}, \cite{ParkF} & \S\S\ref{s1}--\ref{s7}\\
$U_5,U_6$ & $F_n$ & (4.7), (4.8) & \cite[(5.5), (5.6)]{Sun23} & \cite{ParkF} & \S\S\ref{s9}--\ref{s13}\\
$U_7$ & $F_n$ & (4.9) & \cite[(5.7)]{Sun23}, corrected & \cite{ParkF} & \S\S\ref{s1}--\ref{s8}\\
$V_1,V_2$ & $v_n$ & (4.10), (4.11) & \cite[(8)]{Sun14}, \cite[(5.8)]{Sun23} & \cite{ParkV} & \S\S\ref{s14}--\ref{s16}\\\bottomrule
\end{tabular}
\end{center}

\subsection{Statements}
The outer weight of the conjectures involves $n$ only. The inner index $k$ is kept visible throughout, so that a second moment is evaluated from the same data. For a weight $L(n,k)$ affine in $n$ and $k$ and for parameters $(t_j,x_j)$ set
\[
 \av{L}_j=\sum_{n\ge0}\binom{2n}{n}t_j^n
 \sum_{k=0}^n L(n,k)\,\frac{(n+2k)!}{k!^3(n-k)!}\,x_j^{n-k},
\]
the inner sum being taken first, and put $T_j=\pi\av{n+b_j}_j$ and $D_j=\pi\av{k+c_j}_j$. Thus $T_j$ is the outer moment of $(U_j)$ and $D_j$ is its companion in the inner index.

\begin{theorem}[Winding numbers]\label{twind}
Let $r$ be the unique real root of $5r^3-5r+2=0$, and let the parameters for $j=3,4,7$ be
\begin{center}
\begin{tabular}{@{}c r r cc cc@{}}\toprule
 $j$ & $t_j$ & $x_j$ & $b_j$ & $c_j$ & $4t_j$ & $4t_jx_j$\\\midrule
 $3$ & $-1/1728$ & $-324$ & $1/6$ & $1/6$ & $-1/432$ & $3/4$\\
 $4$ & $-1/160$ & $-20$ & $1/4$ & $3/16$ & $-1/40$ & $1/2$\\
 $7$ & $2/135$ & $-27/8$ & $5/24$ & $11/60$ & $8/135$ & $-1/5$\\\bottomrule
\end{tabular}
\end{center}
Then
\begin{align*}
 T_3&=\tfrac4{25}\sqrt{375+120\sqrt{10}},&
 D_3&=\left(-\tfrac12+\tfrac{3\sqrt{10}}{16}\right)T_3,\\
 T_4&=-\tfrac{3r}{2\sqrt2},&
 D_4&=\frac{5-15r}{4(9-15r)}\,T_4,\\
 T_7&=\frac{5\sqrt6+4\sqrt{15}}{16},&
 D_7&=\frac{15\sqrt6+84\sqrt{15}}{120}.
\end{align*}
\end{theorem}

\begin{theorem}[The level-$30$ curve]\label{tmod}
For $j=1,2,5,6$ the parameters, weights and values are as follows.
\begin{center}
\begin{tabular}{@{}c r r r r c c@{}}\toprule
 $j$ & $t_j$ & $x_j$ & $b_j$ & $c_j$ & $T_j$ & $D_j/T_j$\\\midrule
 $1$ & $1/2160$ & $-324$ & $103/357$ & $164/1785$ & $30/119$ & $37/40$\\
 $2$ & $1/3645$ & $486$ & $0$ & $4/35$ & $10/3$ & $29/140$\\
 $5$ & $1/27648$ & $-2160$ & $289/1290$ & $14731/198660$ & $16\sqrt{15}/215$ & $109/154$\\
 $6$ & $1/276480$ & $12096$ & $49/804$ & $1165/17688$ & $10\sqrt{15}/67$ & $217/550$\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{theorem}[Beta integrals]\label{tbeta}
Write $B_n=\binom{2n}{n}$ and
\[
 S(a,b;t)=\sum_{n\ge0}\frac{an+b}{576^n}B_n
 \sum_{k=0}^n\frac{B_k^2 B_{n-k}^2}{\binom nk}t^k,
 \qquad
 A_{nk}(t)=\frac{B_n}{576^n}\,\frac{B_k^2 B_{n-k}^2}{\binom nk}\,t^k .
\]
Then
\[
 \boxed{S(28,5;5)=\frac{9(2+\sqrt2)}{\pi},\qquad
 S(182,31;-25/16)=\frac{189}{2\pi}.}
\]
Moreover
\begin{align*}
 \pi\sum_{n\ge0}\sum_{k=0}^n (84k+13) A_{nk}(5)&=30+36\sqrt2,\\
 \pi\sum_{n\ge0}\sum_{k=0}^n (546k+145) A_{nk}(-25/16)&=420 .
\end{align*}
\end{theorem}

In the normalization of the list, $(U_3)$, $(U_4)$, $(U_7)$ are the values $6T_3/\pi$, $4T_4/\pi$, $24T_7/\pi$ of Theorem~\ref{twind}; the equality of $T_4$ with the radical expression of $(U_4)$ is shown in \S\ref{s7}. In the same way $(U_1)$, $(U_2)$, $(U_5)$, $(U_6)$ are $357T_1/\pi$, $T_2/\pi$, $1290T_5/\pi$, $804T_6/\pi$ in Theorem~\ref{tmod}, and the boxed display of Theorem~\ref{tbeta} is $(V_1)$, $(V_2)$. The inner moments give, for instance,
\[
 \av{60k+11}_7=\frac{15\sqrt6+84\sqrt{15}}{2\pi},\qquad
 \av{14n-5k+2}_7=\frac{15\sqrt6}{4\pi},
\]
the second being a combination of the two weights at the seventh point (\S\ref{s8}).

\subsection{Contributions and earlier proofs}
None of the nine evaluations is new as a statement, and proofs of all of them have been announced. The contributions are two methods of proof, the companion evaluations in the inner index, and a written account of all nine cases in one normalization. They are to be read against the following sources.

In \cite{vHTY} all nine evaluations are stated as open, and the generating function of the second kernel is related there to the hyperelliptic integrals of \cite{vHvSZ}. Jandhyala \cite{Jan} proves $U_1,\dots,U_4$ by modular parametrizations of three rational curves in the parameter plane and leaves \cite[(5.5)--(5.7)]{Sun23} untreated. Park deposited three Lean developments: \cite{Park90} for $U_1$, \cite{ParkF} for $U_2,\dots,U_7$ and \cite{ParkV} for $V_1,V_2$ together with two corollaries for series in $\binom{2k}{k}^2\binom{4k}{2k}$ at quadratic irrational arguments. Each deposit is described as a preliminary version whose main results are formally verified in Lean, with the accompanying manuscript to be deposited separately. The description of \cite{Park90} outlines a rational curve through the parameter point, a level-$30$ Ramanujan--Sato series and a modular equation of degree $7$, which is also the route of \S\S\ref{s9}--\ref{s13} for $j=1$; the public descriptions of \cite{ParkF} and \cite{ParkV} do not indicate the method. The evaluation $(V_2)$ also occurs, as the fifth of ten series, in the note \texttt{ten\_corner\_series\_zh.md} of the anonymous public collection \cite{Atlas}, whose notes were added between 20 and 23 December 2026; there it is written with the sums $\sum_k\binom{2k}k^2\binom{2n-2k}{n-k}^2\binom nk^{-1}16^k(-25)^{n-k}$ and the denominator $9216^n$, which is the same series, and the note refers to a separate note for the proof and makes no statement on the first appearance of the series. No priority is claimed for any of the nine evaluations.

The first contribution is the method of winding numbers behind Theorem~\ref{twind}. It gives a written proof of $U_7$ and a proof of $U_3$, $U_4$ that uses no modular parametrization of the parameter point. The input is a section of a double cover defined over a number field, the three points are treated uniformly, and the output is an integer combination of explicit algebraic numbers. None of the three curves of \cite{Jan} passes through the seventh point (\S\ref{s8}).

The second contribution is the proof of Theorem~\ref{tbeta}. It reduces $V_1$ and $V_2$ to two classical series of Ramanujan \cite{Ram14} by four explicit first-order differential certificates for a one-dimensional beta integral.

The third contribution is the evaluation of the inner moments. In Theorems~\ref{twind} and~\ref{tmod} the same data give $D_j$ together with $T_j$ at all seven points of the first kernel, and the second display of Theorem~\ref{tbeta} comes from the same four certificates as the first. For $j=3,4$ the ratio $D_j/T_j$ also follows from the curve identities of \cite{Jan}, as shown in \S\ref{s8}. The inner-index evaluations are recorded as companions, without a separate claim of priority.

Theorem~\ref{tmod} is the result closest to earlier work, and it is included so that all nine evaluations have a written proof. It places $U_5$ and $U_6$, which \cite{Jan} does not treat, on the level-$30$ curve used there for $U_1$, $U_2$. The interior period data agree with those of Campbell, Cooper and Ye \cite[Theorem~2.4 and Table~39]{CCY}, whose Theorem~2.4 is due to Chan, Chan and Liu \cite{CCL}. What is added is a verification of the two curve identities by differential certificates, a self-contained determination of the four modular values, including the boundary point $X=1/5$, and the ratios $D_j/T_j$.

\subsection{Method of proof}
Figure~\ref{fig:dep} records the dependencies; the three theorems are proved independently of one another.

For Theorem~\ref{twind} a constant-term formula writes the generating series as a period $G(h,q)$ of the double cover $y^2=P$ over a torus (\S\S\ref{s2}--\ref{s3}). Differentiation in the parameters is then, up to exact forms, a combination of logarithmic forms $\dd\beta_w$ attached to sections of the cover that are defined over a number field $\Q(w)$ (\S\S\ref{s4}--\ref{s5}); one linear system gives the combination for the outer and for the inner weight. Lemma~\ref{lem:int} shows, without any transversality assumption, that the period of $\dd\beta_w$ is $-4\pi\ii$ times a winding number. Each moment is therefore an integer combination of explicit algebraic numbers. For $U_3$ and $U_4$ the symmetries leave one integer, which a rational enclosure of $T_j$ determines. For $U_7$ two integers remain. B\'ezout's theorem bounds both by $18$, and the product of the candidate difference with its conjugate over $\Q(\sqrt6)$ is a rational number with denominator $256$, which a short interval forces to vanish (\S\ref{s7}).

For Theorem~\ref{tmod} two identities along a rational curve express the outer moment through a weight-two form on $X_0(30)$ (\S\ref{s10}); the modular coordinate is identified by a Schwarzian equation (\S\ref{s11}), its four special values are isolated as roots of modular equations of degrees $2$, $7$, $11$ (\S\ref{s12}), and the derivative is obtained by implicit differentiation at the diagonal (\S\ref{s13}).

For Theorem~\ref{tbeta} the second kernel is a one-dimensional integral of the Gauss function ${}_2F_1(\frac12,\frac12;1;\cdot)$ against the arcsine measure (\S\ref{s14}). Along four paths a first-order operator applied to the weighted integrand is an exact derivative (\S\ref{s15}), so each weighted integral is an explicit multiple of its initial value, a classical series of Ramanujan or zero (\S\ref{s16}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  node distance=4.5mm and 5mm,
  box/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, inner sep=3pt, text width=41mm, minimum height=8mm},
  thm/.style={box, very thick},
  arr/.style={-{Stealth[length=2mm]}, semithick}]
\node[box] (A1) {constant term on a torus;\\ rational enclosures (\S\ref{s2})};
\node[box, below=of A1] (A2) {variation formula \eqref{eq:var};\\ forms $\dd\beta_w$, \eqref{eq:db} (\S\ref{s3})};
\node[box, below=of A2] (A3) {three sections \eqref{eq:sec} over $\Q(w)$ (\S\ref{s4})};
\node[box, below=of A3] (A4) {decomposition \eqref{eq:solve}:\\ one matrix, two weights (\S\ref{s5})};
\node[box, below=of A4] (A5) {Lemma~\ref{lem:int}: integer periods \eqref{eq:winding}; bound $|\nu_w|\le18$ (\S\ref{s6})};
\node[thm, below=of A5] (A6) {Theorem~\ref{twind}: $U_3$, $U_4$, $U_7$\\ enclosures and norm (\S\ref{s7})};
\node[box, right=of A1] (B1) {curve identities \eqref{eq:jf}, \eqref{eq:level} by differential certificates (\S\ref{s10})};
\node[box, below=of B1] (B2) {eta quotient, Schwarzian equation and pullback (\S\ref{s11})};
\node[box, below=of B2] (B3) {modular equations $\Phi_2$, $\Phi_7$, $\Phi_{11}$; real roots (\S\ref{s12})};
\node[box, below=of B3] (B4) {implicit differentiation at the diagonal (\S\ref{s13})};
\node[thm, below=of B4] (B5) {Theorem~\ref{tmod}: $U_1$, $U_2$, $U_5$, $U_6$ (\S\ref{s9})};
\node[box, right=of B1] (C1) {beta integral (I) (\S\ref{s14})};
\node[box, below=of C1] (C2) {four certificates (D) (\S\ref{s15})};
\node[box, below=of C2] (C3) {two series of Ramanujan \cite{Ram14}};
\node[thm, below=of C3] (C4) {Theorem~\ref{tbeta}: $V_1$, $V_2$ and inner weights (\S\ref{s16})};
\draw[arr] (A1)--(A2); \draw[arr] (A2)--(A3); \draw[arr] (A3)--(A4); \draw[arr] (A4)--(A5); \draw[arr] (A5)--(A6);
\draw[arr] (B1)--(B2); \draw[arr] (B2)--(B3); \draw[arr] (B3)--(B4); \draw[arr] (B4)--(B5);
\draw[arr] (C1)--(C2); \draw[arr] (C2)--(C3); \draw[arr] (C3)--(C4);
\end{tikzpicture}
\caption{Dependencies among the results. The three columns are independent. Section~\ref{s8} compares the corrected seventh series with the printed one and with the curves of \cite{Jan}; it is not used in the proofs.}\label{fig:dep}
\end{figure}

\subsection{Scope}
Only real series are treated; the congruences of \cite{Sun23} remain separate questions. Varying the parameters of the two kernels leads to curves of identities and to a bilinear identity for $1/\pi^2$, which are the subject of the companion paper \cite{PartII}. None of those results is used below.

\section{Three evaluations by winding numbers}\label{s1}
Sections~\ref{s1}--\ref{s7} prove Theorem~\ref{twind}. The moments $T_j=\pi\av{n+b_j}_j$ and $D_j=\pi\av{k+c_j}_j$ and the parameters for $j=3,4,7$ are those of its statement; the last two columns of the table there are the coordinates $q_j=4t_j$ and $h_j=4t_jx_j$ used from \S\ref{s2} on. The inner sum is taken first throughout.

\subt{The corrected case.}
Writing out the last row in the normalization of \cite{Sun23} gives
\[
 \boxed{\displaystyle
 \sum_{n\ge0}\binom{2n}{n}(24n+5)\left(\frac{2}{135}\right)^n
 F_n(-27/8)=\frac{3(5\sqrt6+4\sqrt{15})}{2\pi} .}
\]
Here $F_n(x)=\sum_{k=0}^n(n+2k)!\,x^{n-k}/(k!^3(n-k)!)$ as in \S\ref{s0}. The factor before $24n+5$ matters even though the series without it also converges rapidly. With the factor, the constant-term series of \S\ref{s2} is the binomial series of $(1-L)^{-1/2}$, and the moments are periods of the double cover $y^2=P$ of \S\ref{s3}. Without it the binomial series is replaced by a geometric series, the sum is the Gauss function displayed in \S\ref{s8}, and the two numbers differ.

\subt{Relation to the conjectures.}
The $T_j$ correspond to (4.5), (4.6) and (4.9) in van Hoeij, Tsai and Ye \cite{vHTY}. The first two agree with (5.3) and (5.4) in Sun \cite{Sun23} after rescaling. Jandhyala \cite{Jan} proves these two, and his curve identities also imply the corresponding $D_j$, as explained in \S\ref{s8}. For $j=7$ we use the outer binomial coefficient of \cite{vHTY}. The version printed in \cite[(5.7)]{Sun23} omits it and is false as printed; \S\ref{s8} gives an explicit bound. The congruences that motivate (5.7) in \cite[Conjecture~5.3]{Sun23} contain the coefficient, so the omission is a misprint. The method in the next six sections treats the three points uniformly.

\section{The torus and rational enclosures}\label{s2}
Write $q=4t,\ h=4tx,\ S=1+u+v$ and $L=hS+qS^3/(uv)$. Write $\Gamma$ for the torus $|u|=R_1,\ |v|=R_2$, oriented by the arguments in that order. On the radii below we have $|L|<\rho=19/20$.
\begin{center}
\begin{tabular}{@{}cccccc@{}}\toprule
$j$ & $R_1$ & $R_2$ & boxes in the four charts & max.\ depth & interval for $10^5 T_j$\\\midrule
3 & $4/25$ & $17/100$ & $4,4,4,1$ & 1 & $(439482,439483)$\\
4 & $49/100$ & $12/25$ & $4,4,4,4$ & 1 & $(123005,123006)$\\
7 & $18/5$ & $5/2$ & $16,4,4,4$ & 3 & $(173371,173372)$\\\bottomrule
\end{tabular}
\end{center}
The coefficient of $q^kh^{n-k}$ in $\ct_{u,v} L^n$ is
$\binom nk [u^kv^k]S^{n+2k}=(n+2k)!/(k!^3(n-k)!)$. Thus
\[
 G(h,q)=\frac{1}{(2\pi\ii)^2}\int_\Gamma
 \frac{\dd u}{u}\wedge\frac{\dd v}{v}\,(1-L)^{-1/2}
 \quad\text{gives}\quad G(h_j,q_j)=\av{1}_j .
\]
The principal binomial expansion converges uniformly on $\Gamma$ and in a neighbourhood of the parameters by compactness. Its grouped series can be differentiated there. The operators for $n$ and $k$ are respectively
$\delta_n=h\partial_h+q\partial_q$ and $\delta_k=q\partial_q$.

\subt{Contour bound.}
Use the four charts $(e,f)=(+,+),(+,-),(-,+),(-,-)$ with
\[
 u=eR_1\frac{1+\ii X}{1-\ii X},\quad
 v=fR_2\frac{1+\ii Y}{1-\ii Y},\qquad -1\le X,Y\le1.
\]
The frequencies of $|L|^2$ in either angle are at most three in absolute value. Therefore $(\rho^2-|L|^2)(1+X^2)^3(1+Y^2)^3$ is a real rational polynomial of bidegree at most $(6,6)$. Map each coordinate from $[0,1]$ to $[-1,1]$ by $z\mapsto2z-1$. Express the result in the tensor Bernstein basis of degree six using coefficients $\binom{i}{m}/\binom6m$ for $z^m$ at index $i$. If any coefficient is nonpositive, split both axes in half and repeat by de Casteljau subdivision. Positive coefficients suffice since the basis forms a nonnegative partition of unity. The table counts the terminal boxes.

\subt{Enclosing $T_j$.}
Sum the first $N=512$ groups exactly. Since $\binom{2n}{n}/4^n\le1$, the error before multiplication by $\pi$ is bounded by
\[
 \rho^N\left(\frac{N+b_j}{1-\rho}+\frac{\rho}{(1-\rho)^2}\right)<10^{-7}.
\]
Use $\pi=16\arctan(1/5)-4\arctan(1/239)$ with alternating truncations through indices 11 and 12 starting at zero. The resulting inequalities in the table and all the positivity tests are reproducible with \texttt{bounds.py}.

\section{From binomial moments to logarithmic forms}\label{s3}
Put
\[
 a=1/S,\qquad g=-qu/v,\qquad D=(a-h)(a-1)^2,\qquad
 P=ag\big(g^2+(D-2q)g+q^2\big).
\]
Use the two-sheeted surface $y^2=P$. The branch of $y$ on the lifted torus is fixed by the signed Jacobian
\[
 J_0=a^2g(u+v),\qquad y=J_0\sqrt{1-L}.
\]
Indeed, direct substitution gives $P=J_0^2(1-L)$ and
$\dd a\wedge\dd g=J_0\,\dd\log u\wedge\dd\log v$.
Here $S\ne0$ because $R_1+R_2<1$ or $R_1-R_2>1$. Also $u+v\ne0$ since $R_1\ne R_2$. Hence $\Omega=\dd a\wedge\dd g/y$ pulls back to the integrand in \S\ref{s2} and has no poles on a neighbourhood of the lifted cycle. Integrals below are taken on the parametrized torus, so the change need only be locally invertible.

\subt{Variation.}
For either $\delta=\delta_n$ or $\delta_k$, varying parameters at fixed $a,g$ differentiates $1/y$ by the factor $-\delta P/(2P)$. The coordinate motion keeps $a$ constant and has velocity $g\,\partial_g$. On each local sheet its extra term is the Lie derivative $\dd\iota_{g\partial_g}\Omega$, since $\dd\Omega=0$. These primitives agree on overlaps along the lifted torus by the chosen branch. They integrate to zero. Thus for an offset $b$,
\begin{equation}
 (\delta+b)G=\frac{1}{(2\pi\ii)^2}\int_\Gamma
 \left(b-\frac{\delta P}{2P}\right)\Omega .
 \label{eq:var}
\end{equation}
Equation \eqref{eq:var} can also be confirmed by substitution. Since $\dd\iota_{g\partial_g}\Omega=(1-gP_g/(2P))\,\Omega$, it is equivalent to the two identities
\[
 1-\frac{gP_g+\delta_nP}{2P}=\frac{L}{2(1-L)},\qquad
 1-\frac{gP_g+\delta_kP}{2P}=\frac{qS^3/(uv)}{2(1-L)},
\]
whose right-hand sides are the logarithmic derivatives of $(1-L)^{-1/2}$ under $\delta_n$ and $\delta_k$. They follow from $P=J_0^2(1-L)$ and
\[
 gP_g+\delta_nP=3P-J_0^2,\qquad gP_g+\delta_kP=3P-ag^2D,\qquad
 ag^2D-P=-ag(g-q)^2=J_0^2\,\frac{qS^3}{uv}.
\]

\subt{A polynomial construction.}
Take any section in \S\ref{s4}, with coordinates $g=N/V^2$, $y=Y/V^3$. Write $d=V^2$, $C=dg-N$, and $I=N^{-1}\bmod d$. Define
\begin{align*}
 H_2&=YVI^2\bmod d,& Z&=(YV-H_2N^2)/d,\\
 H_1&=ZI\bmod d,& H_0&=(Z-H_1N)/d.
\end{align*}
The divisions are exact. For $H=H_0+H_1g+H_2g^2$, one has $H(a,N/d)=Y/V^3$, whence $C\mid H^2-P$ by primitivity of $C$ over $\Q(w)[a]$. Put
\[
 f_w=H/y,\qquad \beta_w=f_w\,\frac{\dd C}{C},
 \qquad [A,B]=A_a B_g-A_g B_a.
\]
Differentiation off $C=0$ gives
\begin{equation}
 2P\,\dd\beta_w=\Res_w\Omega,\qquad
 \Res_w=\frac{2P[H,C]-H[P,C]}{C}.
 \label{eq:db}
\end{equation}
The quotient is polynomial. Indeed $[H^2-P,C]\equiv0\bmod C$ and $H^2\equiv P\bmod C$. In particular the derivative in \eqref{eq:db} extends across $C=0$ on the lifted cycle, even though its displayed primitive can have poles.

\section{Three sections and their defining fields}\label{s4}
In each case $w$ runs through all roots of the indicated irreducible polynomial. The entries $V,N,Y$ are polynomials in $a$ over $\Q(w)$, with the corresponding $q,h$ from \S\ref{s1}. The checks required of the data are
\begin{equation}
 \gcd(N,V^2)=1,\qquad
 Y^2=aN\left(N^2+(D-2q)NV^2+q^2V^4\right).
 \label{eq:sec}
\end{equation}
The two sides of the second identity can be compared after reduction by the defining polynomial, coefficient by coefficient in $a$.

\subt{Case 3.} Use
\[
 1272384000w^4-5876625w^2+16384=0.
\]
Set
\begin{align*}
 v_0&=(1804800w^2+91825)/120311,&
 z_0&=(50-47v_0)/16,\qquad z_1=z_0/3,\\
 K&=(4371v_0-3125)/6400,&
 \ell&=(155v_0-109)/282.
\end{align*}
Then take
\begin{align*}
 V&=a-v_0,\qquad N=w^2a(a-z_0)^2(a-z_1)^2,\\
 Y&=\tfrac w2 a(a-z_0)(a-z_1)
       \left(K a(a-z_0)^2 V^2+\ell D(a-z_1)^2\right).
\end{align*}
Here the change $w\mapsto-w$ preserves $C$ and negates $H$.

\subt{Case 4.} Use
\[
 w^3-w+2/5=0,\qquad z=\tfrac54(1-w^2)-w/2,\qquad K=w/2-5w^2/4.
\]
Then take
\[
 V=a-w,\qquad N=K^2 a(a-z)^2,\qquad
 Y=\tfrac{K^2}{2}\,a(a-z)\left(aD+(a-z)^2V^2\right).
\]

\subt{Case 7.} Use
\[
 w^4+w^3+\tfrac{23}{12}w^2+\tfrac56 w+\tfrac5{12}=0 .
\]
Define
\begin{align*}
 \ell&=-\tfrac{82}{135}w^3-\tfrac59w^2-\tfrac{1141}{810}w-\tfrac{479}{1620},
 & \lambda&=-\ell^2/5,\\
 z&=-w^2/5,& v_0&=-(w+\tfrac12)^2/5.
\end{align*}
The section is
\begin{align*}
 V&=a-v_0,\qquad N=\lambda(a-z)^2,\\
 Y&=\frac{a\lambda(a-z)(a-1)}{300}
 \left(300a^2+(120w^2+60w+45)a-8w^2-4w-5\right).
\end{align*}
The small degree of $N$ here gives the intersection bound in \S\ref{s6}. All three sections are supplied as exact data. No completeness assertion about a search for sections is required.

\section{Recovering the two weights from one matrix}\label{s5}
For a vector field $V_* = X\partial_a+Y_*\partial_g$ at fixed parameters use
\[
 \mathcal E(X,Y_*)=2P(X_a+(Y_*)_g)-XP_a-Y_*P_g .
\]
Then $2P\,\dd\iota_{V_*}\Omega=\mathcal E(X,Y_*)\Omega$. For each of $\delta_n,\delta_k$ we solve the Laurent polynomial identity
\begin{equation}
 \boxed{\mathcal E(X,Y_*)+\Tr_{\Q(w)/\Q}\!\left(m(w)\Res_w\right)-2bP=-\delta P .}
 \label{eq:solve}
\end{equation}
Here $b$ is unknown. Differentiate $P$ before inserting the particular parameters. Only the right-hand side changes when we pass to the second weight.

\subt{A reproducible elimination.}
Start with the following 39 columns, ordered first by component, then by increasing $i$ and increasing $l$ for each $i$.
\begin{align*}
 \mathcal E(a^ig^l,0)&,\quad 0\le i\le4,\quad l=-1,0,1,\\
 \mathcal E(0,a^ig^l)&,\quad 0\le i\le7,\quad l=0,1,2.
\end{align*}
Append $\Tr(w^i\Res_w)$ for $0\le i<[\Q(w):\Q]$ in order and finally $-2P$. Multiply all columns and both right-hand sides by $g$ and take coefficients of the distinct monomials in $a,g$ in lexicographic order. The trace of a coefficient is the trace of multiplication in the power basis.

The resulting systems have 51 rows and respectively 44, 43 and 44 unknowns. In all three systems the ranks are 35 for the first 39 columns, 37 after the traces and 38 after $-2P$. Neither right-hand side increases the rank. Thus $b$ is forced within this ansatz. Set the nonpivot columns of the reduced row echelon solution to zero. With indexing from zero these are $25,28,31,34,39$ and additionally $41$ in the two quartic cases.
\begin{center}
\begin{tabular}{@{}c c c l@{}}\toprule
$j$ & $\delta$ & $b$ & $m(w)$\\\midrule
3 & $\delta_n$ & $1/6$ & $-34301595w/7699904+702196920w^3/120311$\\
3 & $\delta_k$ & $1/6$ & $-19454961w/7699904+96224040w^3/120311$\\
4 & $\delta_n$ & $1/4$ & $9w/4+15w^2/4$\\
4 & $\delta_k$ & $3/16$ & $5w/16+15w^2/16$\\
7 & $\delta_n$ & $5/24$ & $37w/144+11w^3/12$\\
7 & $\delta_k$ & $11/60$ & $949w/360+107w^3/30$\\\bottomrule
\end{tabular}
\end{center}
The companion script \texttt{solve.py} reconstructs the vector fields and checks \eqref{eq:solve} as a Laurent identity for both columns. Their only possible poles are at $g=0$, disjoint from $\Gamma$. By \eqref{eq:var} and \eqref{eq:db} the contribution of the vector field vanishes on integration. What remains is the sum over conjugates of $m(w)\int_\Gamma\dd\beta_w$, divided by $(2\pi\ii)^2$.

\section{Integer periods without transversality assumptions}\label{s6}
The integrals of the forms $\dd\beta_w$ over the torus are now identified with winding numbers. No assumption is made on the position of the curve $C=0$ relative to $\Gamma$.
\begin{lemma}\label{lem:int}
For every section above and each embedding of its field,
\[
 \nu_w=-\frac{1}{4\pi\ii}\int_\Gamma \dd\beta_w\in\mathbb Z.
\]
More precisely, $\nu_w$ is the winding number of $C$ along the boundary of the open set $O\subset\Gamma$ constructed in the proof. We have $\nu_{\bar w}=-\nu_w$. In case 3 also $\nu_{-w}=-\nu_w$.
\end{lemma}
\begin{proof}
All functions are pulled back to the torus $\Gamma$. There $y=J_0\sqrt{1-L}$ is smooth without zeros, so $f=f_w=H/y$ is smooth. By \S\ref{s3} we have $H^2-P=C\,\Xi$ for a polynomial $\Xi$. Hence $f^2-1=C\,L_0$ with $L_0=\Xi/P$ smooth on $\Gamma$.

The set $\{C\ne0\}$ is dense in $\Gamma$. Indeed, $\Gamma$ is a totally real surface in the space of $(u,v)$, the map $(u,v)\mapsto(a,g)$ has nonzero Jacobian near $\Gamma$ by \S\ref{s3}, and a holomorphic function of two variables that vanishes on an open piece of a totally real surface vanishes identically, which $C$ does not.

By Sard's theorem there is a regular value $\tau\in(0,4)$ of $|f-1|^2$. Let $O=\{|f-1|^2<\tau\}$, an open subset of $\Gamma$ with smooth boundary. Every zero of $C$ lies at $f=1$ or $f=-1$, so $\partial O$ avoids the zeros; those with $f=1$ lie in $O$ and those with $f=-1$ in the interior of $\Gamma\setminus O$. On $\overline O$ we have $f\ne-1$, and the form $(f-1)\,\dd C/C$ extends smoothly as $L_0\,\dd C/(f+1)$. On the closed complement of $O$ we have $f\ne1$ and use $(f+1)\,\dd C/C=L_0\,\dd C/(f-1)$. Where $C\ne0$ the exterior derivative of either form is $\dd f\wedge\dd C/C=\dd\beta_w$, since $\dd C/C$ is closed. By density and continuity both derivatives equal the smooth form $\Res_w\Omega/(2P)$ of \eqref{eq:db}, the regular extension of $\dd\beta_w$.
Stokes' theorem on the two pieces, whose boundaries are $\partial O$ with opposite orientations, gives
\[
 \int_\Gamma\dd\beta_w
 =\int_{\partial O}(f-1)\frac{\dd C}{C}-\int_{\partial O}(f+1)\frac{\dd C}{C}
 =-2\int_{\partial O}\frac{\dd C}{C}.
\]
Thus $\nu_w=(2\pi\ii)^{-1}\int_{\partial O}\dd C/C$ is the winding number of $C$ on the boundary of $O$, oriented as the boundary of $O$ for the orientation of $\Gamma$ fixed in \S\ref{s2}. This includes the case of empty boundary.

Conjugation of $u,v$ maps $\Gamma$ to itself and preserves its orientation, since it reverses both angles. It conjugates $L$, the principal branch of $\sqrt{1-L}$ and all coefficients, so it pulls $\beta_{\bar w}$ back to $\overline{\beta_w}$. Hence $\int_\Gamma\dd\beta_{\bar w}$ is the complex conjugate of $\int_\Gamma\dd\beta_w$. Since the integral is imaginary this gives the first symmetry. In case 3 changing $w$ to $-w$ preserves $C$ and negates $H$, hence negates $\beta_w$.
\end{proof}
For either row of \S\ref{s5} the normalized moment, multiplied by $\pi$, is consequently
\begin{equation}
 \ii\sum_w m(w)\nu_w
   =-2\sum_{\Imn w>0}\nu_w\,\Imn m(w).
 \label{eq:winding}
\end{equation}
Indeed $(2\pi\ii)^{-2}\int_\Gamma\dd\beta_w=\ii\nu_w/\pi$, and a real root contributes nothing because $\nu_w=-\nu_w$ there. In particular the integers used for the two weights are the same.

\subt{Degree bound for case 7.}
Let $w$ be any of the four roots of the quartic of \S\ref{s4}. The winding of $C$ on $\partial O$ equals that of
\[
 F=vS^2C=-qu(1-v_0 S)^2-\lambda v(1-zS)^2 .
\]
Indeed $vS^2$ has no zeros on $\Gamma$, so $\dd\log(vS^2)$ is a closed form on $\overline O$ and integrates to zero over $\partial O$. The restriction of $F$ to $\Gamma$ is a smooth map from a surface to $\mathbb C=\mathbb R^2$. By Sard's theorem it has regular values $\epsilon$ with $|\epsilon|<\min_{\partial O}|F|$. Replace $F$ by $G_*=F-\epsilon$ for such a value. The boundary winding is unchanged, the zeros of $G_*$ on $\Gamma$ are nondegenerate, and by the degree formula the winding equals the signed count of the zeros inside $O$. On the torus these zeros also satisfy
\[
 G_*^\#(u,v)=u^3v^3\overline{G_*(R_1^2/\bar u,R_2^2/\bar v)}=0 ,
\]
a polynomial equation in $(u,v)$ with conjugated coefficients. The two polynomials have total degrees at most 3 and 6. On $\Gamma$ we have $G_*^\#=u^3v^3\overline{G_*}$. At a zero the restrictions of the two differentials to the tangent plane of $\Gamma$ are therefore $\dd G_*$ and $u^3v^3\dd\overline{G_*}$, with nonzero wedge product since the zero is nondegenerate. As $\Gamma$ is totally real, the holomorphic differentials $\dd G_*$ and $\dd G_*^\#$ are then linearly independent at that point. Hence the complex intersection is transverse there, and no common component passes through such a point. Common factors can be removed, and B\'ezout's theorem bounds the number of these points by $3\cdot6$. Thus
\[
 |\nu_w|\le18\qquad\text{for each of the four embeddings of case 7.}
\]

\section{Separating the algebraic values}\label{s7}
Write $m_n,m_k$ for the two polynomials in a given case. The radical identities below are polynomial reductions, also checked at the end of \texttt{solve.py}.

\subt{Case 3.}
Choose $w=\alpha+\ii\gamma$ in the first quadrant. The quadratic in $w^2$ gives
\[
 M=|w|^2=\frac{4\sqrt{10}}{3525},\quad
 A=\Re(w^2)=\frac{5876625}{2\cdot1272384000},\quad
 \alpha^2=\frac{M+A}{2},\quad \gamma^2=\frac{M-A}{2}.
\]
For $m=m_1w+m_3w^3$, we get $\Imn m=\gamma(m_1+m_3(M+2A))$. Substitution gives
\[
 4\Imn m_n=\tfrac4{25}\sqrt{375+120\sqrt{10}}\in(4,5),
 \qquad \frac{\Imn m_k}{\Imn m_n}=-\tfrac12+\tfrac{3\sqrt{10}}{16}.
\]
The other upper root is $-\bar w$. Its term in \eqref{eq:winding} is identical by the two symmetries. Hence $T_3=-4\nu_w\Imn m_n$. The interval for $T_3$ forces $\nu_w=-1$.

\subt{Case 4.}
The cubic has negative discriminant and $-4/3<r<-1$. Its upper root is $w=-r/2+\ii\sqrt{3r^2/4-1}$. On inserting it we get
\[
 2\Imn m_n=\tfrac{9-15r}{2}\sqrt{3r^2/4-1}
            =-\tfrac{3r}{2\sqrt2}\in(1,3/2),\qquad
 \frac{\Imn m_k}{\Imn m_n}=\frac{5-15r}{4(9-15r)} .
\]
The middle equality follows by squaring and reducing modulo $5r^3-5r+2$, with both sides positive. Again $\nu_w=-1$ by \S\ref{s2}. To compare with \cite{vHTY}, set $A_0=(145+30\sqrt6)^{1/3}$ and $B_0=25/A_0$. Both $10+A_0+B_0$ and $15r^2$ exceed 15 and solve $x^3-30x^2+225x-540=0$. The polynomial is strictly increasing there. Thus $T_4=\sqrt{30}(5+A_0)/(20\sqrt{A_0})$.

\subt{Case 7.}
The upper roots and their contributions are
\[
 w_\pm=-\tfrac14+\ii\sqrt{(37\pm8\sqrt{10})/48},\qquad
 B_\pm=-2\Imn m_n(w_\pm)=\frac{5\sqrt6\pm4\sqrt{15}}{16}.
\]
By \eqref{eq:winding}, $T_7=jB_++lB_-$ with $j=\nu_{w_+}$ and $l=\nu_{w_-}$, and $|j|,|l|\le18$ by the degree bound of \S\ref{s6}, which holds for each embedding. By \S\ref{s2} and squaring rational bounds for the radicals, $T_7$ and $B_+$ both belong to $(1.7337,1.7338)$. Put $\Delta=T_7-B_+$, so that $|\Delta|<10^{-4}$, and let $\Delta'$ interchange $B_+$ and $B_-$ in this expression. Then $|\Delta'|<74$ since $|B_\pm|<2$. Yet
\[
 \Delta\Delta'=\frac{150(j-1+l)^2-240(j-1-l)^2}{256}.
\]
The numerator is an integer multiple of $30$, so a nonzero product has size at least $30/256>74/10^4$. Thus the product vanishes. The field automorphism fixing $\sqrt6$ and negating $\sqrt{15}$ interchanges the factors, so $\Delta=0$. Rational independence of the two radicals gives $(j,l)=(1,0)$. Finally $D_7=-2\Imn m_k(w_+)=(15\sqrt6+84\sqrt{15})/120$. \hfill$\square$

\section{The missing factor and earlier parametrizations}\label{s8}
The comparisons that follow are not used in the proofs. They measure the discrepancy in the printed seventh series, relate the inner weights for $j=3,4$ to the curve identities of \cite{Jan}, and show that those curves do not reach the seventh point.
\subt{Sun's printed equation.}
Write $F_n(x)=\sum_{k=0}^n (n+2k)!\,x^{n-k}/(k!^3(n-k)!)$. Without the outer $\binom{2n}{n}$, the left side in \cite[(5.7)]{Sun23} is
\[
 A=\sum_{n\ge0}(24n+5)(2/135)^n F_n(-27/8).
\]
On the unit torus $|xS+S^3/(uv)|\le 81/8+27$ at this $x$. Multiplication by $2/135$ gives $11/20$. With $\sigma=11/20$ the tail after $n=24$ is at most
\[
 \sigma^{25}\left(\frac{605}{1-\sigma}+\frac{24\sigma}{(1-\sigma)^2}\right).
\]
Direct rational summation through 24 gives $6.427<A<6.429$, whereas $3(5\sqrt6+4\sqrt{15})/(2\pi)>13$. The version \cite[(4.9)]{vHTY} includes the outer coefficient and uses $n+5/24$. Its evaluation is exactly $T_7/\pi$.

The number $A$ has a closed form of a different nature. Summing first over $n-k$ gives
\[
 \sum_{n\ge0} F_n(x)v^n=\frac{1}{1-xv}\,
 {}_2F_1\left(\tfrac13,\tfrac23;1;\frac{27v}{(1-xv)^3}\right)
\]
for small $|v|$, and both sides are analytic for $|v|\le2/135$ when $x=-27/8$. At $v=2/135$ the argument of the Gauss function is $3200/9261$. Hence $A$ is the value of $(24\,v\partial_v+5)$ applied to this function, a combination of ${}_2F_1(\frac13,\frac23;1;\cdot)$ and its derivative at $3200/9261$ with numerical value $6.4281396796\ldots$, in agreement with the enclosure. The outer binomial coefficient is thus the feature that replaces this Gauss function by a period of the double cover of \S\ref{s3}.

\subt{Two earlier curve identities.}
For cases 3 and 4, Jandhyala \cite[Table 1 and Prop.~3.1(A)]{Jan} uses $g_0(z)=G(U(z),V(z))$, $H_*=(\delta_nG)(U,V)$ and $L_z=z\,\dd/\dd z$. His relation is $H_*=Jg_0+F L_zg_0$. The branch of $G$ is the one continued from the origin. At our two points the radial segment lies in the region $h<1,\ q\le0$ of his integral, and \S\ref{s2} gives uniform continuation on that same segment. Thus the germs and their partial derivatives agree.
Put $A_*=L_zU/U$, $B_*=L_zV/V$. The chain rule gives
\[
 L_zg_0=A_*H_*+(B_*-A_*)\,(\delta_kG)(U,V).
\]
At either endpoint $F(B_*-A_*)\ne0$. Elimination therefore yields
\[
 (\delta_k+c_j)G=\lambda_j(\delta_n+b_j)G,\quad
 \lambda_j=\frac{1/F-A_*}{B_*-A_*},\quad
 c_j=\frac{J}{F(B_*-A_*)}+b_j\lambda_j .
\]
For case 3 the scale is $9z/32-1/8$ at $z=(2\sqrt{10}-4)/3$. For case 4 it is $(50z^2-65z+20)/24$ at the root of $10z^3-25z^2+20z-4$ in $(0.29,0.30)$. There $r=-5z^2/2+21z/4-5/2$. These are exactly the ratios in \S\ref{s1}. The substitutions can be checked in \texttt{compare.py}. This comparison is independent of the proof in \S\S\ref{s2}--\ref{s7}.

\subt{A limit of the direct substitution.}
None of the three parametrizations $(U,V)$ in \cite[Table 1]{Jan} goes through the corrected seventh point $(h,q)=(-1/5,8/135)$. In each case the numerators of $U+1/5$ and $V-8/135$ in reduced form have gcd one in $\Q[z]$. The reduced numerator of $U$ has larger degree than its denominator, excluding $z=\infty$. These polynomial checks in \texttt{compare.py} only exclude direct substitution. A different transformation could still relate the periods.

\subt{A second weight at the corrected point.}
Combining the two case-7 weights in \S\ref{s1} gives
\[
 \av{14n-5k+2}_7=\frac{15\sqrt6}{4\pi}.
\]
Indeed $7(24n+5)-12(14n-5k+2)=60k+11$. Thus only two of these three weights are independent.

\section{Four evaluations on the level-30 curve}\label{s9}
Sections~\ref{s9}--\ref{s13} prove Theorem~\ref{tmod}. Of the three theorems it overlaps most with earlier work, as explained in \S\ref{s0}; the proof is written out so that the four cases and their inner moments rest on verifications given here. We retain $\av{\,\cdot\,}_j$, $T_j$ and $D_j$ from \S\ref{s0}. The four evaluations are \cite[(4.3), (4.4), (4.7), (4.8)]{vHTY} in that order. Write $\theta_z=z\,\dd/\dd z$.

Use a local coordinate $z$ and the pullback
\[
 h(z)=\frac{4z(1-3z)}{1-4z},\qquad q(z)=\frac{4z^4}{1-4z},
 \qquad X=\frac{z}{1-4z},\qquad g_0=G(h(z),q(z)).
\]
Write $M=(\delta_nG)(h(z),q(z))$. The two curve identities are
\begin{align}
 M&=Jg_0+F\theta_z g_0,\qquad
 J=\frac{6z(z-1)(4z-1)}{5(18z^2-8z+1)},\quad
 F=\frac{2(z+1)(3z-1)(4z-1)}{5(18z^2-8z+1)},\label{eq:jf}\\
 g_0&=\frac{Z(X)}{1-4z},\qquad
 Z(X)=\frac{\mathcal D\log X}{\sqrt{\mathcal G(X)}},\quad
 \mathcal G(X)=(1+5X)(1+4X)(1+X)(1-4X).\label{eq:level}
\end{align}
Here $\mathcal D=Q\,\dd/\dd Q$ for the modular nome $Q$ defined in \S\ref{s11}. Thus
\[
 M+bg_0=\beta(\theta_X+\lambda)Z,\qquad
 \beta=\frac{F}{(1-4z)^2},\qquad
 \lambda=\frac{(J+b)(1-4z)}{F}+4z .
\]
\begin{center}
\begin{tabular}{@{}crrccc@{}}\toprule
$j$ & $z$ & $X$ & $\beta$ & $\lambda$ & $\pi(\theta_X+\lambda)Z$\\\midrule
 1 & $-1/6$ & $-1/10$ & $9/85$ & $4/21$ & $50/21$\\
 2 & $1/9$ & $1/5$ & $8/5$ & $2/3$ & $25/12$\\
 5 & $-1/12$ & $-1/16$ & $33/172$ & $5/22$ & $64\sqrt{15}/165$\\
 6 & $1/24$ & $1/20$ & $42/67$ & $11/28$ & $5\sqrt{15}/21$\\\bottomrule
\end{tabular}
\end{center}
The last column times $\beta$ gives $T_j$. The elimination in \S\ref{s8} gives $c_j$ and $D_j/T_j$ with $(U,V)=(h,q)$. These substitutions are checked in \texttt{curve.py}.

\subt{A short route from the literature.}
Equations \eqref{eq:jf}--\eqref{eq:level} follow from \cite[Table 1, (4)--(5), Props.~3.1 and 4.3]{Jan}, with $X=1/(R_{30}-4)$. In particular both $j=5,6$ lie on the very same curve. The interior data in the last column follow from \cite[Thm.~2.4 and Table 39]{CCY}. For $X=1/5$ one needs continuation at the boundary. All four verifications are given in \S\S\ref{s10}--\ref{s13}, including a direct check of the modular inputs. For $j=1$ the outline agrees with the public description of \cite{Park90}.

\section{Two differential certificates for the level-30 curve}\label{s10}
Write $s=2z$, $\theta=s\partial_s$, $q=s^4/(4(1-2s))$, $h=s(2-3s)/(1-2s)$. Throughout $-1/3\le s\le2/9$, differentiation gives $|h|\le3/5$, $0\le q\le1/540$. Thus on radii $3/20,3/20$ one has $|L|\le 5837/6075<1$ by the triangle inequality. These radii are used only for the constant term. For the change in \S\ref{s3} we use distinct radii near zero, where either choice yields the same series.

\subt{Scalar differential equation.}
Put $Q_0=4(1-2s)$, $P_0=Q_0(uv-qS^3-huvS)$, $N_0=1$, and
\[
 N_{i+1}=P_0(\theta N_i+N_i\,\theta Q_0/(2Q_0))-(i+\tfrac12)N_i\theta P_0.
\]
Then $\theta^i$ multiplies the integrand in \S\ref{s2} by $N_i/P_0^i$. Define the following polynomials.
\begin{align*}
 C_3&=(s+2)(2s-1)^3(3s-2)(4s-1),\\
 C_2&=3s(2s-1)^3(18s^2+13s-10),\\
 C_1&=s(2s-1)(312s^4-151s^3-150s^2+106s-18),\\
 C_0&=2s(144s^5-159s^4+9s^3+45s^2-16s+2).
\end{align*}
For the explicit polynomial $A=A(u,v)$ supplied in \texttt{curve.py} and $B=A(v,u)$ the polynomial identity
\[
 2\sum_{i=0}^3 C_iN_iP_0^{3-i}
 =P_0(A+2uA_u+B+2vB_v)-5(uA P_{0,u}+vB P_{0,v})
\]
holds over $\Q(s)$. Dividing by $2P_0^3$ and multiplying by the integrand gives the exterior derivative of its contraction by $(uA,vB)/P_0^2$. Therefore $\sum C_i\theta^i g_0=0$. Since $C_3(0)=-4$ and the other coefficients vanish there, the analytic solution with constant term one is unique.

\subt{Radial moment.}
Use $P$ of \S\ref{s3}. Put $c=q/(1-s)^2$, $f=c\,a(a-s)^2$ and
\[
 H=\frac{a(a-s)}2\left(
 \frac{s^2(a-1)(a-s)^2}{2(1-2s)}
 +\frac{s^2a(a-h)(a-1)}{2(1-s)^2}\right).
\]
Here $P(a,f)=cH^2$. Put $A_0=-3s(s-2)(2s-1)$, $B_0=-(s+2)(2s-1)(3s-2)$ and $C_*=5(9s^2-8s+2)$. The second identity in the script is
\[
 2A_0P-B_0\theta P-C_*\delta_nP
 =\mathcal E(X_*,Y_*)+\frac{3s^2(2s-1)}{s-1}\frac{2PH_a-H(P_a+f_aP_g)}{g-f}.
\]
In $\theta P$ vary along the curve at fixed $a,g$. The last quotient is $2P\,\dd((H/y)\dd\log(g-f))/\Omega$. The supplied vector has no pole on the lifted torus for small $s\ne0$. At radii $1/100,1/50$, $|g/q|=1/2$ while $|f/q|$ tends uniformly to $|a|^3\ge(100/103)^3$. Both primitives are regular there. Integrating gives $A_0g_0+B_0\theta g_0+C_* M=0$, hence \eqref{eq:jf} by continuation.

\section{The modular coordinate and its differential equation}\label{s11}
For $\Imn\tau>0$ put $Q=e^{2\pi\ii\tau}$ and $\eta_d=\eta(d\tau)$. Following the level-30 parametrizations of \cite{Jan,CCY}, use
\[
 V=\frac{\eta_1\eta_2\eta_{15}\eta_{30}}{\eta_3\eta_5\eta_6\eta_{10}},
 \qquad R=V+V^{-1}-2,\qquad T=R+4,\qquad X=1/R,\quad z=1/T.
\]
The usual eta-quotient criterion gives a modular function $V$ of trivial character on $\Gamma_0(30)$. The two weighted sums of exponents are both 24 and the weighted product $\prod d^{e_d}$ is one. At a cusp of denominator $c\mid30$ the order equals $(30/24c)\sum e_d\gcd(c,d)^2/d$. In the order $1,2,3,5,6,10,15,30$ these are $1,1,-1,-1,-1,-1,1,1$. There are no interior zeros or poles. Thus $R$ and $T$ each have eight simple poles.

\subt{Schwarzian check.}
Use the two polynomials from \cite[Lemma 4.2]{Jan}, reproduced here for computation.
\begin{align*}
 H(y)&=y(y-8)(y-4)(y-3)(y+1),\\
 B(y)&=y^8-22y^7+225y^6-1292y^5+4436y^4\\
     &\hspace{20mm}-8304y^3+5124y^2+2016y+6912 .
\end{align*}
The weight-eight expression
\[
 H(T)^2\{2(\mathcal DT)(\mathcal D^3T)-3(\mathcal D^2T)^2\}
 + B(T)(\mathcal DT)^4
\]
is modular by the chain rule for the Schwarzian derivative. In a cusp parameter the same expression holds up to the weight-eight slash operation and a nonzero constant from the width. Thus the pole order is at most 12 at every cusp. The index of $\Gamma_0(30)$ is 72. By the valence formula a nonzero expression has order at infinity at most $8\cdot72/12+7\cdot12=132$. Exact expansion in \texttt{mod30.py} gives order at least 151, so it vanishes.

\subt{Pullback.}
Write $A=\log Q$ locally as a function of $s=2/T$. With primes meaning $\dd/\dd s$, the chain rule now gives
\[
 \{A,s\}:=\frac{A'''}{A'}-\frac32\Big(\frac{A''}{A'}\Big)^2
 =\frac{B(2/s)}{2H(2/s)^2}\frac4{s^4}=:\mathcal S.
\]
Use $w^2=(1+z)(1-3z)(1-8z)$, $w(0)=1$. Set $p=(\log(sw))'$ and $b=\mathcal S/2+p'/2+p^2/4$. Since $(A')^{-1/2}$ satisfies $y''+\mathcal S y/2=0$, the function $u=(swA')^{-1/2}$ satisfies $u''+pu'+bu=0$. The equation for $u^2$ has ordinary derivative coefficients
$1,3p,p'+2p^2+4b,2b'+4pb$ in descending order. They agree with the monic form of the equation in \S\ref{s10} by substitution. Since $u^2(0)=1$, we obtain
\[
 g_0=u^2=\frac{\mathcal D\log z}{w}=\frac{Z(X)}{1-4z}
\]
near zero, using $\mathcal G(X)=w^2/(1-4z)^4$. Section~\ref{s12} establishes the continuation needed for all four evaluations.

\section{Determining the four modular values}\label{s12}
Write $x(t)=X(\sigma e^{-2\pi t})$ for $\sigma=\pm1$ and let $L$ be 30 for $+$ and 60 for $-$. Then $x(t)=x(1/(Lt))$. Indeed the corresponding maps of the two vertical lines are represented by
\[
 W_{30}=\begin{pmatrix}0&-1\\30&0\end{pmatrix},
 \qquad W_{15}=\begin{pmatrix}15&-8\\30&-15\end{pmatrix}.
\]
These Atkin--Lehner maps normalize $\Gamma_0(30)$. On cusp denominators they toggle the prime factors of $30$ and $15$, respectively, as follows also by reducing the image of $1/c$ under each matrix. They preserve the orders of $V$ listed in \S\ref{s11}. Thus $V(W\tau)/V(\tau)$ is constant. Each map has a fixed point in the upper half-plane, so the constant is one.

\subt{Exact modular equations.}
For $N=2,7,11$ form a symmetric polynomial $\Phi_N(A,B)$ of bidegree at most $(d,d)$, with $d=4,8,12$ respectively. Solve for a relation among the symmetrized monomials $A^iB^j$ with $0\le j\le i\le d$ evaluated at $(R(Q),R(Q^N))$. In the following test put $K=16(N+1)^2$. Equate coefficients from $-d(N+1)$ through $K$ to zero. There is a one-dimensional nullspace in each case. The script \texttt{mod30.py} finds the vector on an initial segment and checks every coefficient through $K$.

These finite checks suffice. Both functions are meromorphic on $X_0(30N)$, pulled back by $\tau\mapsto\tau,N\tau$ from $X_0(30)$. Both maps have degree $e=2$ for $N=2$ and $e=N+1$ otherwise, by the congruence subgroup index formula and Fricke conjugation. Each pullback has pole divisor of degree $8e$. The total pole degree of the relation is at most $16de\le K$. Its zero at infinity has order at least $K+1$. Thus the relation holds identically.

\subt{Selection of the real root.}
Let $u=1/\sqrt{NL}$ and $v=Nu$. Since $N$ is odd for the negative sign, the nome at $u$ raised to $N$ is the nome at $v$ in every row. The bounds below ensure $0<|V|<1$ at the nome associated with $v$. The symmetry just proved gives $x(u)=x(v)$, so $R(\sigma e^{-2\pi v})=1/x(v)$ is a root of $\Phi_N(A,A)$.
\begin{center}
\begin{tabular}{@{}c c c c c c r@{}}\toprule
 $j$ & $\sigma$ & $N$ & $L$ & $1000e^{-2\pi v}$ & bracket for $1/x(v)$ & unique root\\\midrule
 1 & $-$ & 7 & 60 & $(116,118)$ & $(-13,-8)$ & $-10$\\
 2 & $+$ & 2 & 30 & $(197,198)$ & $(1,6)$ & $5$\\
 5 & $-$ & 11 & 60 & $(67,69)$ & $(-19,-14)$ & $-16$\\
 6 & $+$ & 7 & 30 & $(48,49)$ & $(15,23)$ & $20$\\\bottomrule
\end{tabular}
\end{center}
For $r=|Q|\le1/5$ one has
\[
 |\log(V/Q)|\le\sum_{d\mid30}\frac{r^d}{(1-r^d)^2},\qquad
 |\mathcal D\log V-1|\le\sum_{d\mid30}\frac{d r^d}{(1-r^d)^3}<1 .
\]
These follow by majorizing the logarithm and its derivative termwise. They give the brackets, $|V|<1$ and $x'\ne0$ on $t\ge v$. Thus the branch in \S\ref{s11} continues monotonically from zero to the listed $X$ and $\mathcal G$ stays positive. The root counts use rational polynomial arithmetic. In particular, $x(t)$ is finite and nonzero for finite $t\ge v$, and symmetry then also makes it regular near $u$.

\section{Implicit differentiation at the diagonal}\label{s13}
For a root $a_0=1/x(v)$ in \S\ref{s12} the derivative $\Phi_{N,B}(a_0,a_0)$ is nonzero. Near $t=u$ put $X=x(t)$ and $Y(X)=x(Nt)$. By symmetry $x'(u)=-Nx'(v)\ne0$, so $Y'(X)=-1$ at the diagonal. For $A=1/X$, $B=1/Y$ the derivatives at that point satisfy
\[
 B''(A)=\frac{2\Phi_{N,AB}-\Phi_{N,AA}-\Phi_{N,BB}}{\Phi_{N,B}},
 \qquad
 Y''(X)=4a_0-a_0^2 B''(a_0).
\]
Here and in the table all partial derivatives of $\Phi_N$ are evaluated at $(a_0,a_0)$. These quantities are invariant under rescaling the equation.
\begin{center}
\begin{tabular}{@{}c r r r r@{}}\toprule
 $j$ & $a_0$ & $B''(a_0)$ & $Y''(1/a_0)$ & $\lambda$\\\midrule
 1 & $-10$ & $-122/315$ & $-80/63$ & $4/21$\\
 2 & $5$ & $56/45$ & $-100/9$ & $2/3$\\
 5 & $-16$ & $-171/880$ & $-784/55$ & $5/22$\\
 6 & $20$ & $367/2800$ & $193/7$ & $11/28$\\\bottomrule
\end{tabular}
\end{center}
Differentiating $x(t)=x(1/(Lt))$ twice gives
$x''(u)=N^2x''(v)+2N x'(v)/u$. Differentiating $Y(x(t))=x(Nt)$ twice and eliminating $x''(u)$ gives
\[
 \frac{x''(v)}{x'(v)}=\frac{Y''}2 x'(v)-\frac1{Nu}.
\]
At $X=x(v)$ we have $Z=-x'(v)/(2\pi X\sqrt{\mathcal G(X)})$. The previous equation now yields
\[
 \boxed{\quad
 \lambda=1+\frac{X\mathcal G'}{2\mathcal G}-\frac{XY''}2,
 \qquad
 (\theta_X+\lambda)Z=\frac{1}{2\pi\sqrt{\mathcal G(X)}}\sqrt{\frac{L}{N}} .
 \quad}
\]
Indeed, in $\theta_X Z$ the logarithmic derivative of $X\sqrt{\mathcal G}$ contributes $-(1+X\mathcal G'/(2\mathcal G))Z$, and the $Y''$ term cancels the remaining multiple of $x'(v)$. This proves the final column in \S\ref{s9} by substitution and completes the level-30 proof. \hfill$\square$

\subt{Boundary and normalization.}
The case $X=1/5$ has been evaluated through analytic continuation of the modular function. No convergence of the Taylor series for $\theta_X Z$ at its circle of convergence is needed. The original binomial sum converges on the full path by \S\ref{s10}. In Sun's original normalizations the last two $T$ values imply
\[
 \av{1290n+289}_5=\frac{96\sqrt{15}}{\pi},\qquad
 \av{804n+49}_6=\frac{120\sqrt{15}}{\pi}.
\]
These two interior specializations are not among the four evaluations of \cite[Theorem 1.1]{Jan}; both belong to the six identities of \cite{ParkF}.

\section{The last two evaluations by beta integrals}\label{s14}
Sections~\ref{s14}--\ref{s16} prove Theorem~\ref{tbeta}. Its boxed evaluations are Sun's equation (8) \cite{Sun14} and Conjecture 5.4, equation (5.8) \cite{Sun23}. Dividing by 28 and 182, respectively, gives (4.10) and (4.11) in \cite{vHTY}. The inner weights are derived at the end of \S\ref{s16}. Recall $B_n=\binom{2n}{n}$.

\subt{A common integral.}
For $|x|,|y|<1$, put $\mu_n=B_n/4^n$, $h(z)=\sum_{n\ge0}\mu_n^2 z^n$ and
\[
 F(x,y)=\sum_{k,j\ge0}\frac{\mu_{k+j}\mu_k^2\mu_j^2}{\binom{k+j}k}x^ky^j,
 \qquad \thx=x\partial_x,\quad\thy=y\partial_y .
\]
The double series and all its derivatives converge normally on compact subpolydiscs by comparison with differentiated geometric series. The summation weights give
\[
 S(a,b;t)=\big[(b+a\thx+a\thy)F\big](t/9,1/9).
\]
Let $\omega(s)=1/\sqrt{s(1-s)}$ and $\lambda=1-(1-xs)(1-ys)$. On the real paths below,
\[
 F(x,y)=\frac1\pi\int_0^1\omega(s)h(\lambda)\,\dd s .\qquad \mathrm{(I)}
\]
Indeed, average $[(1-xsu)(1-ys(1-u))]^{-1/2}$ against the product of two probability measures $\omega(s)\,\dd s/\pi$ and $\omega(u)\,\dd u/\pi$. Expansion gives $F$ by the beta moments $\mathbb E[s^n]=\mu_n$ and $\mathbb E[u^k(1-u)^j]=\mu_k\mu_j/\binom{k+j}k$. With $u=\sin^2\theta$ and $v=\tan\theta$, the inner average becomes
\[
 \frac2\pi\int_0^\infty
 \frac{\dd v}{\sqrt{(1+(1-xs)v^2)(1-ys+v^2)}}.
\]
Putting $v=\sqrt{1-ys}\tan\phi$ gives $\frac2\pi\int_0^{\pi/2}(1-\lambda\sin^2\phi)^{-1/2}\,\dd\phi=h(\lambda)$. On the four paths below, $-25/144\le x\le 5/9$ and $0\le y\le1/4$. Thus we have $|x|,|y|<1$ and $|\lambda|<1$ uniformly for $0\le s\le1$, also in a neighbourhood of each path. This justifies (I) and differentiation under its integral.

\section{Four differential certificates}\label{s15}
For each row define $W(q)=[(A+B\thx+C\thy)F](x(q),y(q))$. The derivatives are taken before substitution. Use the positive square roots.
\[
\begin{array}{c|ccccc}
 & x& y&\rho& q_0 & q_1\\\hline
\mathrm I&1-4q^2&q^2&q&1/2&1/3\\
\mathrm {II}&(1+4q-q^2)/4&q^2&\sqrt{1-q^2}&0&1/3\\
\mathrm {III}&-(1+q)^2/(8(1-q))&q&\sqrt{1-q}&0&1/9\\
\mathrm {IV}&-q^2(2-q)^2/(4(1-q)^2)&q^2&(q-2)(q-1)&0&1/3
\end{array}
\]
{\small\[
\begin{array}{c|ccc}
 &A&B&C\\\hline
\mathrm I&q^2&4q^2&2(1-q^2)\\
\mathrm {II}&(1-q)^2(1+q)/4&(1-q^2)(3-q)/2&-(1-q^2)(1+q^2)/(2q)\\
\mathrm {III}&(1-q)/2&(1-q)(3-q)/(1+q)&2(1-q)\\
\mathrm {IV}&q^3(q-2)&2(q^2-4q+2)(q^2-2q+2)&2(q-1)(q+1)(q+2)(q-2)
\end{array}
\]}
Write $Q=Bxs(1-ys)+Cys(1-xs)$ and $J=Ah(\lambda)+Qh'(\lambda)$. Take $(L,G)$ in row order as
\[
(q,-1),\quad(1-q^2,q),\quad(2(1-q),1),\quad
\left(1,-\frac{2q-3}{(q-2)(q-1)}\right).
\]
We claim
\[
 (L\partial_q+G)J=\omega^{-1}\partial_s\{\omega(P h(\lambda)+T h'(\lambda))\}.\qquad \mathrm{(D)}
\]
The following are explicit certificates for (D).
{\small
\begin{align*}
P_{\rm I}&=2s q^2(1-s),&
T_{\rm I}&=4s^2q^2(1-s)[s(4q^4-q^2)-9q^2+2],\\
P_{\rm II}&=-s(1-s)(1-q)^2(1+q)(2q+1)/2,&
T_{\rm II}&=-s^2(1-s)(1-q)^2(1+q)U/4,\\
P_{\rm III}&=-s(q-1)(s-1),&
T_{\rm III}&=s^2(s-1)V/4,\\
P_{\rm IV}&=\frac{-2q^2s(q-2)(2q-3)(s-1)}{q-1},&
T_{\rm IV}&=\frac{-q^3s^2(q-2)(s-1)Z}{(q-1)^3},\\[-3pt]
\end{align*}
\vspace{-6mm}
\begin{align*}
 U&=(2q^5-7q^4-6q^3-q^2)s+3q^3+8q^2+11q+2,\\
 V&=(q^3+2q^2+q)s-15q^2+18q+1,\\
 Z&=(2q^6-11q^5+20q^4-12q^3)s+3q^4+4q^3-34q^2+44q-16.
\end{align*}}
To verify (D), put $w=(2s-1)/(2s(1-s))$. The coefficients of $h,h',h''$ in the difference of the two sides are
\begin{align*}
 H_0&=LA_q+GA-P_s-wP,\\
 H_1&=L(A\lambda_q+Q_q)+GQ-T_s-wT-P\lambda_s,\\
 H_2&=LQ\lambda_q-T\lambda_s .
\end{align*}
Substitution and expansion give $4\lambda(1-\lambda)H_0+H_2=0$ and $\lambda(1-\lambda)H_1-(1-2\lambda)H_2=0$ in each row. The coefficient recurrence for $h$ gives $z(1-z)h''+(1-2z)h'-h/4=0$. Hence (D) holds, including at zeros of $\lambda$ by continuity. The script \texttt{check\_v.py} checks the eight rational identities by clearing denominators.

\section{Integration and specialization}\label{s16}
The factors $s(1-s)$ in $P,T$ make both boundary terms vanish, since $h,h'$ remain bounded and $\omega(s)s(1-s)=\sqrt{s(1-s)}$. Integration in (D) gives $LW'+GW=0$. Each row has $L\rho'+G\rho=0$ with $L\rho\ne0$ on the closed interval between $q_0$ and $q_1$. In row II use the continuous extension at zero, since $C\theta_y=Cy\partial_y$ and $Cy$ tends to zero. Consequently
\[
 W(q_1)=W(q_0)\,\rho(q_1)/\rho(q_0).
\]

On either coordinate axis $F$ reduces to $f(z)=\sum_{n\ge0}\mu_n^3 z^n$. The two classical evaluations of Ramanujan \cite{Ram14} used here are recorded on page 1 of \cite{Zud09}:
\[
 [(1+6\theta)f](1/4)=4/\pi,\qquad
 [(1+6\theta)f](-1/8)=2\sqrt2/\pi,\qquad\theta=z\partial_z .
\]
Rows I and II start with one quarter of the first evaluation. Row III starts with half of the second, and in row IV $A=Bx=Cy=0$ at the initial point. Therefore
\[
 \pi(W_{\rm I}(q),W_{\rm II}(q),W_{\rm III}(q),W_{\rm IV}(q))
 =(2q,\sqrt{1-q^2},\sqrt{2(1-q)},0),
\]
where each entry is taken on its own interval. The following table rescales each final row by $d$.
\[
\begin{array}{c|cccc}
 & (x,y)\text{ at }q_1 &d&d(A,B,C)\text{ at }q_1&\pi d W(q_1)\\\hline
\mathrm I&(5/9,1/9)&9&(1,4,16)&6\\
\mathrm {II}&(5/9,1/9)&27/4&(1,8,-10)&9\sqrt2/2\\
\mathrm {III}&(-25/144,1/9)&45/4&(5,26,20)&15\\
\mathrm {IV}&(-25/144,1/9)&-81&(5,-182,-560)&0
\end{array}
\]
Combining the first two rescaled rows with coefficients $3,2$ gives $(5,28,28)$ and $18+9\sqrt2$. Combining the last two with coefficients $63/10,-1/10$ gives $(31,182,182)$ and $189/2$. This proves both asserted evaluations.\hfill$\square$

\subt{Inner-index companions.}
For clarity, let
\[
 A_{nk}(t)=\frac{B_n}{576^n}
 \frac{B_k^2 B_{n-k}^2}{\binom nk}\,t^k .
\]
The three entries of each weight vector multiply $1,k,n-k$ respectively. In the first pair use the coefficients $5,8$ and in the second pair $28,1$. This eliminates the third coordinate in each pair and yields
\begin{align*}
 \pi\sum_{n\ge0}\sum_{k=0}^n (84k+13) A_{nk}(5)&=30+36\sqrt2,\\
 \pi\sum_{n\ge0}\sum_{k=0}^n (546k+145) A_{nk}(-25/16)&=420 .
\end{align*}
These consequences use exactly the same four differential certificates and prove the second display of Theorem~\ref{tbeta}. They are recorded as companion weights, with no separate claim of priority.

\section{Code and reproducibility}\label{scode}
The finite computations are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{00\_Double\_sums\_Parts\_I\_II}. The package has two parts. The directory \texttt{anc} holds the programs referred to in the text. After installing the packages listed in \texttt{requirements.txt}, the command \texttt{python run.py}, run with assertions enabled, executes all of them and requires no external data. The directory \texttt{review} holds a second implementation of the computations behind Theorems~\ref{twind}--\ref{tbeta}. It shares no code with the programs in \texttt{anc}.

\subt{What is checked.}
The integer, rational and polynomial calculations use exact arithmetic. In the winding argument, the enclosures distinguish values in an algebraically constrained set. A successful run does not replace the analytic arguments: convergence, analytic continuation, the choice of branches and the cited theorems are addressed in the text.

\begin{center}\small
\begin{tabular}{@{}l p{104mm}@{}}\toprule
File & Mathematical role\\\midrule
\texttt{solve.py} & Verifies the change of variables, section equations and trace columns. Solves the two systems at each point, checks the resulting Laurent identities and reduces the radicals.\\[3pt]
\texttt{bounds.py} & Checks all torus charts with Bernstein coefficients, computes the grouped rational partial sums and certifies the three intervals.\\[3pt]
\texttt{literal.py} & Checks the two formulas for the coefficients through $n=24$ and bounds Sun's printed expression in \S\ref{s8}.\\[3pt]
\texttt{compare.py} & Checks the substitutions in \cite{Jan} for cases 3 and 4, including the companion weights.\\[3pt]
\texttt{curve.py} & Checks the two identities of \S\ref{s10}, the symmetric square of \S\ref{s11} and the substitutions of \S\ref{s9}. It calls \texttt{mod30.py}.\\[3pt]
\texttt{mod30.py} & Constructs the three modular equations, verifies the requisite orders of vanishing, isolates the diagonal roots and computes the derivatives used in \S\ref{s13}.\\[3pt]
\texttt{check\_v.py} & Clears the eight numerators of \S\ref{s15} and checks the boundary coefficients and endpoint combinations of \S\ref{s16}.\\[3pt]
\texttt{crosscheck.py} & Additional diagnostic. Direct sums with analytic tails test all nine outer and nine inner weights. Each target shifted by $10^{-4}$ is also tested and rejected. These checks do not prove equality.\\\bottomrule
\end{tabular}
\end{center}
In \S\ref{s12} the nome bounds use \S\ref{s2} for $\pi$, rational square-root bounds, and the exponential series through index 24 with its tail bounded by the first omitted term divided by $1-x/26$ for $0\le x<26$. The exact coefficient computations supplement the geometric and analytic arguments.

\subt{The second implementation.}
The program \texttt{review/check\_u\_winding.py} redoes \S\S\ref{s1}--\ref{s8} for the three cases with its own arithmetic in $\Q[w]$: the section equations \eqref{eq:sec}, the divisibility $C\mid H^2-P$, the polynomiality of $\Res_w$, the ranks $35$, $37$, $38$, the identity \eqref{eq:solve} for both weights with the tabulated $b$ and $m(w)$, the two identities following \eqref{eq:var}, and the radical identities of \S\ref{s7}. It certifies $|L|<19/20$ on the three tori by ball arithmetic with Taylor remainders, a method different from the Bernstein test of \S\ref{s2}, recomputes the enclosure of $T_7$ and enumerates all pairs $(j,l)$ with $|j|,|l|\le18$; only $(1,0)$ is compatible with the enclosure. A floating-point evaluation of the periods returns $\nu_w=-1$ at the upper roots in cases 3 and 4 and $(\nu_{w_+},\nu_{w_-})=(1,0)$ in case 7. The program \texttt{review/check\_v\_beta.py} redoes \S\S\ref{s14}--\ref{s16}: the beta moments, the identity (D) for the four rows after elimination of $h''$ by the Gauss equation, the relations $L\rho'+G\rho=0$, the end points and the four combinations of rows. The program \texttt{review/check\_level30.py} redoes \S\S\ref{s9}--\ref{s13}: the cusp orders of the eta quotient, the Schwarzian identity to order $151$, the three modular equations, recomputed as one-dimensional null spaces and verified through the orders required in \S\ref{s12}, enclosures of the four nomes and of $R$ at them in ball arithmetic with the uniqueness of the diagonal roots, the derivatives of \S\ref{s13}, and from these the columns $b_j$, $c_j$, $T_j$ and $D_j/T_j$ of Theorem~\ref{tmod}. It confirms exactly that the third-order equation of \S\ref{s10} is the symmetric square stated in \S\ref{s11}. The two identities of \S\ref{s10} and the identification of $g_0$ in \S\ref{s11} are confirmed there as power series to finite order only; their proofs are the polynomial certificates of \texttt{curve.py}. The program \texttt{review/check\_formulas.py} evaluates both moments of all seven series $U_j$ and the closed form of \S\ref{s8} numerically; like \texttt{crosscheck.py} it is a diagnostic and proves nothing.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. obtained the results, wrote the original manuscript and the programs of the directory \texttt{anc}. S.P.M. carried out an independent audit of the arguments, which led to the corrections and additions of the present version and to the second implementation in the directory \texttt{review}.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} The finite computations were verified in exact arithmetic by the programs of the directory \texttt{anc}, and again by the programs of the directory \texttt{review}, which were written during the audit and share no code with the former; the nine series and their companions were also compared numerically with their closed forms. The authors are responsible for the content.

\end{document}